\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Sharp cardinality bounds for directional maximal operators},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={Directional maximal functions, Hilbert transforms, partition trees}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Directional maximal cardinality bounds]{Sharp cardinality bounds for directional maximal operators}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}

\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf1}

\newcommand{\supp}{\operatorname{supp}}

\begin{document}
\begin{abstract}
We establish the sharp finite-cardinality bounds for higher-dimensional directional operators discussed by Di Plinio and Parissis \cite{DPSurvey}: over \(N\) arbitrary directions in \(\R^n\), \(n\ge3\), the all-scale line maximal and directional Hilbert operators (including sharp truncations) have optimal \(L^p\) growth \(N^{(n/p-1)/(n-1)}\) for \(1<p\le2\), without logarithmic loss. In particular the sharp \(L^2\) order \(N^{(n-2)/(2(n-1))}\) extends to uniformly controlled direction-dependent Mikhlin multipliers; thin \(k\)-plane averages of codimension at least two have matching \(L^p\) cardinality bounds for the same \(p\)-range and any prescribed nonempty scale set.
\end{abstract}
\maketitle

\section{Statements and scope}
For $v\in\R^n\setminus\{0\}$ define
\begin{align*}
 M_vf(x)&=\sup_{r>0}\frac1{2r}\int_{-r}^r|f(x-tv)|\,dt,\\
 H_vf(x)&=\frac1\pi\operatorname{pv}\int_\R f(x-tv)\frac{dt}{t},\\
 H_v^*f(x)&=\sup_{r>0}\left|\frac1\pi\int_{|t|>r}f(x-tv)\frac{dt}{t}\right|.
\end{align*}
For a finite set $V$, write $M_V=\sup_{v\in V}M_v$, $H_V=\sup_{v\in V}|H_v|$, and $H_V^*=\sup_{v\in V}H_v^*$. Our Fourier convention makes the multiplier of $H_v$ equal to $-i\operatorname{sgn}(\xi\cdot v)$. Put
\[
 a_n=\frac{n-2}{2(n-1)},\qquad e_{n,p}=\frac{n/p-1}{n-1}.
\]
All constants below may depend on the indicated dimensions and exponents, but not on directions, scales, or $N$.

\begin{theorem}\label{thm:lines}
For $n\ge3$, $N\ge1$, and $1<p\le2$, each of the three operators $T_V=M_V,H_V,H_V^*$ satisfies
\[
 \sup_{\#V\le N}\|T_V\|_{L^p\to L^p}\asymp_{n,p}N^{e_{n,p}},
 \qquad
 \sup_{\#V\le N}\|T_V\|_{L^1\to L^{1,\infty}}\asymp_n N.
\]
In particular the sharp $L^2$ cardinality power is $N^{a_n}$, with no logarithmic loss. The sets $V$ are arbitrary finite nonzero directions and every positive radius is allowed.
\end{theorem}

\begin{theorem}\label{thm:symbols}
For every label $v\in V$, let $m_v$ be $C^n$ on each open half-line and suppose
\[
 A=\sup_{v\in V}\max_{0\le j\le n}\sup_{s\ne0}|s|^j|m_v^{(j)}(s)|<\infty.
\]
If $n\ge3$, then
\[
 \left\|\max_{v\in V}|(m_v(\xi\cdot v)\widehat f(\xi))^\vee|\right\|_2
 \le C_n A N^{a_n}\|f\|_2.
\]
The exponent is optimal uniformly over this normalized symbol class. Different symbols, including at collinear or repeated direction labels, are permitted. There is no additional supremum over dilations or modulations of these symbols.
\end{theorem}

Let $\mathrm{Gr}(k,m)$ be the Grassmannian of unoriented linear $k$-planes. For a finite $\Sigma\subset\mathrm{Gr}(k,m)$ and a nonempty $\mathcal S\subset(0,\infty)$ define
\[
 \mathcal M_{\Sigma,\mathcal S}f(x)
 =\sup_{W\in\Sigma,s\in\mathcal S}\frac1{\omega_k s^k}
   \int_{W\cap B(0,s)}|f(x+y)|\,d\mathcal H^k(y),
\]
where $\omega_k$ is the volume of the unit $k$-ball.
\begin{theorem}\label{thm:thin}
If $c=m-k\ge2$ and $1<p\le2$, then, for every such $\mathcal S$,
\[
 \sup_{\#\Sigma\le N}\|\mathcal M_{\Sigma,\mathcal S}\|_{p\to p}
 \asymp_{m,k,p} N^{((c+1)/p-1)/c}.
\]
At $p=1$ the sharp weak-type order is $N$. The constants are uniform in the nonempty scale set. Thus the $L^2$ order is $N^{(c-1)/(2c)}$, for a single scale as well as for all scales.
\end{theorem}

Katz established the planar all-scale logarithmic bound~\cite{Katz}. Di Plinio and Parissis~\cite{DPP}, Corollary~1.3, obtain the three-dimensional arbitrary-direction positive bound with a polylogarithmic loss; they also discuss earlier sharp estimates for equidistributed directions. Kim and Pramanik~\cite{KP} prove nearly sharp arbitrary-direction Hilbert bounds. The radial lower example used here is classical. Our proof uses Chan's existing partition tree~\cite{Chan}, the smooth facet-switch estimate of~\cite{DPP}, and Honz\'ik's maximal Marcinkiewicz theorem~\cite{Honzik}. The new argument is the exact common-frame projection telescope with globally coordinated crossing counts. Theorems~\ref{thm:lines}--\ref{thm:thin} do not assert optimality for $p>2$, an infinite-direction classification, optimal exponents on every algebraic subvariety, or a general variable-coefficient Calder\'on--Zygmund theorem.

\section{A globally coordinated geometric tree}
Set $d=n-1$ and
\begin{equation}\label{eq:exponents}
 \alpha=1-\frac1d,\quad \alpha_0=1-\frac1{d-1},\quad
 \beta=\frac{\alpha+\alpha_0}{2},\quad
 \gamma=\frac{\alpha_0+\beta}{2}.
\end{equation}
Then $0<\gamma<\beta<\alpha$ for $d\ge2$.

We use the following precise consequence of Chan's construction~\cite{Chan}, Theorems~3.1--3.2, equation~(3) in the final author version. For $q$ generic points of $\R^d$ there is a nested, bounded-branching tree of constant-complexity convex cells, with synchronous levels $\Pi_t$, $t=1,b,b^2,\ldots,b^J\le q<b^{J+1}$. Assigned point sets partition at each refinement, $\#E_C\le2q/t$ for $C\in\Pi_t$, and the terminal cardinality is at most $2b$. For every affine hyperplane the number of level-$t$ cell interiors it crosses is at most
\begin{equation}\label{eq:chan}
 \ell(t)\le C_d\{t^\alpha+t^\beta\log(2+q)\}.
\end{equation}
Here $b=b(d)$ is fixed. This is the global count for the actual cells at one level, not a separate per-parent estimate. Chan's test-set observation transfers the count to every affine hyperplane. The tree is an existing geometric theorem; only its stated properties are used below.

Prune any node with at most $\max(d,2b)$ assigned points. Removing later nodes cannot increase~\eqref{eq:chan}. Every remaining nonterminal cell contains $d+1$ affinely independent points and therefore has nonempty interior. Leaves have bounded cardinality, possibly at different depths. Every path still meets each surviving level at most once.

Divide arbitrary directions into at most $n$ groups according to a coordinate of largest absolute value. In each group normalize that coordinate to one and write
\[
 v(y)=(1,y),\qquad y\in[-1,1]^d.
\]
Small generic perturbations lie in $[-2,2]^d$. For the positive and Hilbert maxima this normalization preserves the operator, or its absolute value. For Theorem~\ref{thm:symbols}, if $v=c_v(1,y)$, replace $m_v(s)$ by $m_v(c_vs)$; every seminorm in its hypothesis is unchanged. All spectral projections within a group are expressed in this one fixed Fourier coordinate system.

\section{An exact projection telescope}
We state the analytic mechanism separately. Let $T_{v,\rho}$ be linear multipliers, where $\rho$ denotes any allowed extra parameter, such as radius. At each nonterminal cell let $P_C$ be an orthogonal Fourier projection. At leaves set $P_C=0$. Suppose there are linear operators $L_{C,v,\rho}$ with
\begin{equation}\label{eq:exactlow}
 (T_{v,\rho}-L_{C,v,\rho})(I-P_C)=0\quad(v\in E_C),
\end{equation}
and with local maximal norm at most $K(m)$ when $\#E_C\le m$. At leaves use $L=T$ and a fixed bound, absorbed into $K$. Assume
\begin{equation}\label{eq:overlap}
 \sum_{C\in\Pi_t}\one_{\supp P_C}(\xi)\le\ell(t)
 \quad\text{for almost every }\xi\ne0.
\end{equation}
The root is handled separately by a harmless additional one.

\begin{lemma}\label{lem:telescope}
Under these assumptions,
\begin{equation}\label{eq:receiver}
 \left\|\sup_{v,\rho}|T_{v,\rho}f|\right\|_2
 \le C_d\sum_{t=b^j\le q}
 [t^{\alpha/2}+t^{\beta/2}\sqrt{\log(2+q)}]
 K(\lceil2q/t\rceil)\|f\|_2.
\end{equation}
\end{lemma}
\begin{proof}
Put $g_{\rm root}=f$ and, for every child $C$ of $A$, set
\[
 g_C=P_Cg_A,\qquad u_C=(I-P_C)g_A.
\]
The Fourier multiplier producing a nonroot $g_A$ is the product of the projections on its path. Each factor has modulus at most one, hence
\[
 |\widehat g_A|\le\one_{\supp P_A}|\widehat f|,
 \qquad
 \sum_{A\in\Pi_t}\|g_A\|_2^2\le(1+\ell(t))\|f\|_2^2.
\]
There is no requirement that parent and child spectral supports be nested. Indeed, if $A$ has depth $j$, then $\widehat g_A(\xi)=\widehat f(\xi)\prod_{C\preceq A,\ C\ne\mathrm{root}}\one_{\supp P_C}(\xi)$. Squaring gives at most $|\widehat f(\xi)|^2\one_{\supp P_A}(\xi)$ since each factor is zero or one. Summing and applying Plancherel yields the preceding overlap bound. For a child $C$ of $A$, the orthogonal projection identity gives
$\|u_C\|_2^2=\|g_A\|_2^2-\|P_Cg_A\|_2^2\le\|g_A\|_2^2$. If $B_d$ is the uniform number of children,
\[
 \sum_{C:\operatorname{par}(C)\in\Pi_t}\|u_C\|_2^2
 \le B_d\sum_{A\in\Pi_t}\|g_A\|_2^2\le B_d(1+\ell(t))\|f\|_2^2.
\]
This is the bounded-branching estimate:
\begin{equation}\label{eq:edgeenergy}
 \sum_{C:\,\operatorname{par}(C)\in\Pi_t}\|u_C\|_2^2
 \le C_d(1+\ell(t))\|f\|_2^2.
\end{equation}
For the path carrying a fixed $v$, identity~\eqref{eq:exactlow} yields
\[
 T_{v,\rho}g_A-T_{v,\rho}g_C=L_{C,v,\rho}u_C.
\]
Since the leaf projection is zero, summation on the path gives the exact identity
\begin{equation}\label{eq:path}
 T_{v,\rho}f=\sum_{C\text{ on the path},\ C\ne\mathrm{root}}
 L_{C,v,\rho}u_C.
\end{equation}
The same parameter $\rho$ occurs in every term. Each path uses at most one edge in each parent level. Thus the pointwise maximal function is bounded by the sum over levels of the maximum over that level's edges of their local maximal outputs. More precisely, let $\mathcal E_t$ denote the children of nodes at parent level $t$, and $L_C^*h=\sup_{v\in E_C,\rho}|L_{C,v,\rho}h|$. Then
\[
 \sup_{v,\rho}|T_{v,\rho}f|
 \le\sum_t\max_{C\in\mathcal E_t}L_C^*u_C
 \le\sum_t\Big(\sum_{C\in\mathcal E_t}|L_C^*u_C|^2\Big)^{1/2}.
\]
Using the local $L^2$ bound with a monotone envelope for $K$ and $\# E_C\le2q/t$ gives
\[
\begin{aligned}
 \|\sup_{v,\rho}|T_{v,\rho}f|\|_2
 &\le\sum_t\Big(\sum_{C\in\mathcal E_t}\|L_C^*u_C\|_2^2\Big)^{1/2}\\
 &\le C_d\sum_t K(\lceil2q/t\rceil)(1+\ell(t))^{1/2}\|f\|_2 .
\end{aligned}
\]
By \eqref{eq:chan}, $(1+\ell(t))^{1/2}\le C_d(t^{\alpha/2}+t^{\beta/2}\sqrt{\log(2+q)})$, proving the lemma. If the root is already a leaf, the bounded-cardinality estimate suffices.
\end{proof}

In particular, if $K(m)\le C m^{\gamma/2}$, the right side of~\eqref{eq:receiver} is at most
\begin{equation}\label{eq:sum}
\begin{split}
 &C q^{\gamma/2}\sum_{t=b^j\le q}
 [t^{(\alpha-\gamma)/2}+t^{(\beta-\gamma)/2}\sqrt{\log(2+q)}]\\
 &\qquad\le C[q^{\alpha/2}+q^{\beta/2}\sqrt{\log(2+q)}]
 \le C_dq^{\alpha/2}.
\end{split}
\end{equation}
For completeness, if $s>0$ and $b^J\le q<b^{J+1}$,
\[
 \sum_{j=0}^J(b^j)^s=\frac{b^{s(J+1)}-1}{b^s-1}\le\frac{b^s}{b^s-1}q^s.
\]
Apply this with $s=(\alpha-\gamma)/2$ and $s=(\beta-\gamma)/2$. Both exponents are positive. The last inequality follows from
\[
 \sup_{q\ge1}q^{-(\alpha-\beta)/2}\sqrt{\log(2+q)}<\infty.
\]
Constants are not multiplied along the depth of the tree.

\section{Positive all-scale line averages}
Choose an even nonnegative Schwartz kernel $\psi$ with $\int\psi=1$, positive in a neighborhood of zero, whose Fourier transform $\varphi$ is smooth and supported in $[-1,1]$. Such a kernel is obtained by squaring the inverse transform of a suitable smooth compactly supported even function and normalizing. Set
\[
 \widehat{A_{v,r}f}(\xi)=\varphi(r\xi\cdot v)\widehat f(\xi),
 \qquad A_Ef=\sup_{v\in E,r>0}|A_{v,r}f|.
\]
In physical space,
$A_{v,r}f(x)=\int_{\R}f(x-tv)r^{-1}\psi(t/r)dt$ (with the Fourier convention fixed above). Choose $\rho_0,c_0>0$ with $\psi(u)\ge c_0$ for $|u|\le\rho_0$. At scale $r=s/\rho_0$ this gives
\[
 A_{v,s/\rho_0}|f|(x)\ge\frac{c_0\rho_0}{s}\int_{-s}^s|f(x-tv)|dt .
\]
Conversely $\psi(u)\le C(1+|u|)^{-2}$. On $|t|\le r$ the integral is at most $2CM_vf$; on the annulus $2^jr<|t|\le2^{j+1}r$ the integrand is bounded by $C r^{-1}2^{-2j}|f(x-tv)|$ and the integral by $C2^{-j}M_vf$. Sum over $j\ge0$. Therefore $M_Vf\le C A_V(|f|)$ and $A_V f\le C M_V f$. Let $F_j(m)$ be the worst-case $L^2$ norm of $A_E$ for at most $m$ directions in $\R^j$.

For a nonterminal cell $C$, clip its closure by $[-3,3]^d$. The resulting compact convex polytope has boundedly many facets. For $y\in E_C$, choose a nearest boundary point $z(y)$ and put
\[
 s(y)=|y-z(y)|,\qquad\delta(y)=\min(1,s(y)),\qquad
 w(y)=(1,z(y)).
\]
Every comparison direction belongs to a bounded union of projectivized linear hyperplanes: a facet $a\cdot z=c$ corresponds to $a\cdot x'=cx_0$. Moreover
\begin{equation}\label{eq:angle}
 \sin\angle(v(y),w(y))\le\min(1,|y-z(y)|)=\delta(y).
\end{equation}
Indeed $v(y)\wedge w(y)=v(y)\wedge(0,z-y)$ and $|w(y)|\ge1$.

Let $R=\sqrt{1+4d}$ and $\epsilon=(8R^2)^{-1}$. For $\delta(y)>0$ define the high cone by
\begin{equation}\label{eq:cone}
 |\xi\cdot v(y)|\le\epsilon\delta(y)|v(y)||\xi|.
\end{equation}
If $\xi=(a,\zeta)$ has norm one and satisfies~\eqref{eq:cone}, then $|\zeta|\ge1/(4R)$. Otherwise
\[
 |a+\zeta\cdot y|\ge\sqrt{15}/4-1/4>1/(8R),
\]
contradicting~\eqref{eq:cone}. Consequently the affine hyperplane
$H_\xi=\{z:a+\zeta\cdot z=0\}$ has distance from $y$ at most
\[
 \frac{|a+\zeta\cdot y|}{|\zeta|}
 \le4R^2\epsilon\delta(y)=\delta(y)/2\le s(y)/2.
\]
The open $s(y)$-ball about $y$ lies inside the clipped cell. Thus $H_\xi$ crosses the original cell interior. This uses the actual distance to the boundary; a fixed-width thickening would not give the needed crossing count.

Let $P_C$ be the sharp projection onto the union of these cones over $y\in E_C$ with $\delta(y)>0$. At leaves take $P_C=0$. The geometric argument proves~\eqref{eq:overlap} in the original common Fourier frame. Let $P_{\le s}$ be a fixed smooth radial cutoff, equal to one on $|\xi|\le s$. Write $\delta(v)=\delta(y)$ for $v=v(y)$ and define
\[
 L_{C,v,r}=A_{v,r}P_{\le(r\epsilon\delta(v)|v|)^{-1}}
 \quad(\delta(v)>0),\qquad L_{C,v,r}=A_{v,r}\quad(\delta(v)=0).
\]
At leaves again use $L=A$. The multiplier of $A-L$ is supported where
$|r\xi\cdot v|\le1$ and $r\epsilon\delta(v)|v||\xi|\ge1$. It therefore lies in~\eqref{eq:cone}, proving~\eqref{eq:exactlow} for every radius.

We next prove the needed facet-switch inequality directly. Its comparison mechanism is the one in Di Plinio--Parissis~\cite[Lemma~2.3]{DPP}. Write \(h=r\epsilon\delta(v)|v|\), let \(K\) be the Schwartz convolution kernel of the fixed radial cutoff at frequency one, and use \(K_h(u)=h^{-n}K(u/h)\). For \(\delta(v)>0\), convolution of \(A_{v,r}\) with this cutoff gives
\[
 L_{C,v,r}f(x)=
  \int_{\R}\int_{\R^n}r^{-1}\psi(t/r)K_h(x-tv-u)f(u)\,du\,dt.
\]
The clipped cell lies in a fixed box. Therefore \( |v-w|\le C_d\delta(v)\), even when \(s(v)>1\), and \(h\ge r\epsilon\delta(v)\). In particular
\[
 1+\frac{|x-tw-u|}{h}
 \le \left(1+\frac{|x-tv-u|}{h}\right)
      \left(1+C_d\epsilon^{-1}|t|/r\right).
\]
Take \(M>n+1\). Schwartz decay permits the estimate
\[
 |\psi(t/r)K_h(x-tv-u)|
 \le C_{d,M}(1+|t|/r)^{-2}
       h^{-n}(1+|x-tw-u|/h)^{-M}.
\]
Here the factor of growth \((1+C_d\epsilon^{-1}|t|/r)^M\) from the preceding triangle estimate is paid by choosing the Schwartz bound on \(\psi\) of order \(M+2\). Let \(M_{\rm ball}\) be the ordinary centered maximal operator over balls in \(\R^n\). On \(|u-a|\le h\), and on the annuli \(2^jh<|u-a|\le2^{j+1}h\), integration yields
\[
 \int_{\R^n}h^{-n}(1+|a-u|/h)^{-M}|f(u)|du
 \le C_n\left(1+\sum_{j\ge0}2^{j(n-M)}\right)M_{\rm ball}f(a).
\]
Consequently
\[
 |L_{C,v,r}f(x)|
 \le C_d\int_{\R}r^{-1}(1+|t|/r)^{-2}
                 M_{\rm ball}f(x-tw)\,dt
 \le C_d M_w(M_{\rm ball}f)(x).
\]
In the last step the central interval costs \(C M_w(M_{\rm ball}f)\) and each outer annulus costs \(C2^{-j}M_w(M_{\rm ball}f)\). If \(\delta(v)=0\), \(w=v\) lies on a facet and the same comparison follows directly from the smooth line kernel, since \(M_{\rm ball}f\ge|f|\) almost everywhere. This proves the desired bound without any dependence on the geometry of the simplex, the size of \(h\), or the radius \(r\). Express the comparison set as a union of at most \(C_d\) direction sets \(W_\nu\) contained in linear hyperplanes; each has at most \(\#E_C\) labels. By the comparison \(M_{W_\nu}\lesssim A_{W_\nu}\) on nonnegative functions already proved, the \(d\)-dimensional Fubini bound, and the fixed \(L^2\) bound for \(M_{\rm ball}\), we obtain
\begin{equation}\label{eq:lowpositive}
 \left\|\sup_{v\in E_C,r>0}|L_{C,v,r}h|\right\|_2
 \le C_d F_d(\#E_C)\|h\|_2.
\end{equation}
The fixed $\epsilon$ is absorbed in $C_d$. The comparison family lies in finitely many linear hyperplanes, and invertible linear conjugacy and Fubini reduce each to the $d$-dimensional model. This has no dependence on the cell's aspect ratio or facet angles. Bounded leaves have a uniform local estimate by the one-direction maximal theorem.

For $d=2$, Katz's theorem~\cite{Katz} implies
$1+F_2(m)\le C\log(2+m)\le C_d m^{\gamma/2}$. For $d\ge3$, the inductive conclusion in ambient dimension $d$ is
\[
 1+F_d(m)\le C_dm^{(d-2)/(2(d-1))}
 =C_dm^{\alpha_0/2}\le C_dm^{\gamma/2}.
\]
Apply Lemma~\ref{lem:telescope} with~\eqref{eq:lowpositive}, then~\eqref{eq:sum}. This proves $F_{d+1}(q)\le C_dq^{\alpha/2}$ for generic points in one chart. Summing the at most $n$ chart groups proves the positive $L^2$ upper estimate.

For completeness the restriction to generic points is removed as follows. Approximate the finitely many labels by generic chart points. On a Schwartz input, each smooth average at a fixed radius converges pointwise by dominated convergence. The supremum over rational radii is bounded by the pointwise lower limit of the perturbed suprema. Fatou proves the same norm bound for the original directions. For each fixed direction, Fubini and the one-dimensional kernel show continuity in positive radius on almost every line. Rational radii thus recover all radii. Density is justified independently by the crude finite union of one-direction $L^2$ bounds. The comparison with $M_V$ then gives the stated positive operator bound on all $L^2$ inputs.

\section{Hilbert transforms and sharp tail truncations}
For a nonterminal cell use the full interior-crossing set
\[
 \Gamma_C^\times=\{(a,\zeta):\exists y,z\in C^\circ,
                 \ a+\zeta\cdot y<0<a+\zeta\cdot z\}.
\]
It is measurable by testing a countable dense set of interior pairs. Its sharp Fourier projection again satisfies~\eqref{eq:overlap}. Fix an actual representative $w_C\in E_C$. If two assigned points, even on the boundary, have strictly opposite signs, moving each slightly toward an interior point preserves those signs and makes the connecting segment interior. Thus, outside $\Gamma_C^\times$ and finitely many null Fourier hyperplanes,
\begin{equation}\label{eq:sign}
 (H_v-H_{w_C})(I-P_C)=0\quad(v\in E_C).
\end{equation}
To see equality of signs when no crossing occurs, let $u\in C^\circ$. If a point $y\in C$ has positive sign $s_y=a+\zeta\cdot y>0$, then the point $(1-\varepsilon)y+\varepsilon u$ has sign $(1-\varepsilon)s_y+\varepsilon s_u>0$ for sufficiently small $\varepsilon>0$, and belongs to $C^\circ$ by convexity and the interior ball at $u$. The same applies to a negative point. Thus two opposite nonzero signs imply an interior crossing. For fixed finite directions the exceptional hyperplanes $\xi\cdot v=0$ form a null set. Outside it and the crossing mask all sign symbols are identical. The local family has norm one, since $H_{w_C}$ is a single $L^2$ contraction. Leaves are bounded unions. Lemma~\ref{lem:telescope} and the geometric sum with $K=O_d(1)$ give
\begin{equation}\label{eq:Hilbert}
 \|H_V\|_{2\to2}\le C_nN^{a_n}.
\end{equation}
The strict-sign localization is classical; compare~\cite{KP}. Here it is charged using the global level count rather than recursively multiplied local bounds. Direction perturbations pass to the limit in $L^2$ because the sign multipliers converge away from a null hyperplane. The difference of finite maxima is bounded by the sum of the individual output differences.

For the genuine maximal truncation, put $B_{v,r}=A_{v,r}H_v$. The full crossing mask contains both the sign-disagreement set and every facet high cone of~\eqref{eq:cone}. Commutativity of Fourier multipliers therefore gives the exact identity
\begin{equation}\label{eq:truncatedlow}
 (B_{v,r}-L_{C,v,r}H_{w_C})(I-P_C)=0.
\end{equation}
The local maximal norm is at most $C_dF_d(\#E_C)$: apply~\eqref{eq:lowpositive} to the actual input $H_{w_C}h$. At a leaf, each full $B_{v,r}$ family is bounded by the one-direction smooth maximal theorem on $H_vh$, and there are boundedly many labels. The same telescope and the already proved positive-dimensional induction yield
\begin{equation}\label{eq:B}
 \left\|\sup_{v,r}|A_{v,r}H_vf|\right\|_2\le C_nN^{a_n}\|f\|_2.
\end{equation}
This is a single fixed Hilbert transform inside each local receiver, not a composition of two large directional maximal operators.

To compare with sharp tails, let $h=H\psi$ on $\R$. For $|t|\le2$, subtract $\psi(t)$ in the principal-value integral on $|s-t|\le1$; bounded derivative and the integrable remainder give $|h(t)|\le C$. If $|t|\ge2$, on $|s|\le|t|/2$ use
\[
 \left|\frac1{t-s}-\frac1t\right|\le\frac{2|s|}{t^2}.
\]
On the complement use Schwartz decay, subtracting $\psi(t)$ again on the symmetric unit interval around the pole. The omitted mass is rapidly decreasing. Since $\int\psi=1$, this proves
\[
 h(t)=\frac1{\pi t}+O(|t|^{-2}),\qquad
 \left|\frac{\one_{|t|>1}}{\pi t}-h(t)\right|\le C(1+|t|)^{-2}.
\]
After scaling, the difference between the sharp tail kernel at $r$ and the kernel of $A_{v,r}H_v$ is bounded by $Cr^{-1}(1+|t|/r)^{-2}$. Its convolution with $|f|$ is at most $CM_vf$: the annulus $2^jr<|t|\le2^{j+1}r$ costs $C2^{-j}M_vf$, and the central interval costs $CM_vf$. Consequently
\begin{equation}\label{eq:tailcomparison}
 H_V^*f\le\sup_{v,r}|A_{v,r}H_vf|+CM_Vf.
\end{equation}
Equations~\eqref{eq:B} and~\eqref{eq:tailcomparison} give the sharp $L^2$ upper bound. The integral defining a sharp tail is absolutely convergent on $L^2$ fibers because $\one_{|t|>r}/t\in L^2(dt)$. Its dependence on $r>0$ is continuous. Thus the result concerns the actual integrals at all radii, not only an abstract density extension. Generic perturbations first pass on Schwartz inputs at rational radii; Fatou and the crude finite sum of one-direction bounds complete the extension.

\section{Lower bounds and interpolation}
For small $\delta>0$ choose a $\delta$-net $V$ on the unit sphere with $\#V\le C_n\delta^{-(n-1)}$. Let $f=\one_{B(0,3\delta)}$ and $1/4\le|x|\le1/2$. A chosen unit $v$ satisfies $|v-x/|x||\le\delta$. For $|t-|x||\le\delta$,
\[
 |x-tv|\le |x-|x|v|+|t-|x||\le\tfrac32\delta.
\]
Hence $M_Vf(x)\ge\delta$ using the interval $[-1,1]$. The support of $f(x-tv)$ is entirely in a fixed positive bounded interval for sufficiently small $\delta$: negative $t$ give $|x-tv|\ge|x|>3\delta$, and $||x|-|t||\le3\delta$ is necessary. The Hilbert kernel therefore has no sign cancellation there, and $H_Vf(x)\ge c\delta$. Choosing a truncation radius smaller than the interval's positive distance to zero gives the same lower bound for $H_V^*$.

The annulus has fixed positive measure, whereas $\|f\|_p\asymp_n\delta^{n/p}$. Take $\delta=C'_nN^{-1/(n-1)}$ so that $\#V\le N$. For all three operators,
\[
 \|T_V\|_{p\to p}\ge c_{n,p}\delta^{1-n/p}
 =c_{n,p}N^{e_{n,p}},\qquad
 \|T_V\|_{1\to1,\infty}\ge c_n\delta^{1-n}=c_nN.
\]
Small $N$ are covered by one direction. This is the classical radial lower construction, included to specify all parameters and the absence of Hilbert cancellation.

For the upper weak $(1,1)$ estimate use the one-direction fiber theorem and a union bound, giving $C_nN$. Marcinkiewicz interpolation with the proved $L^2$ bound gives, for $1<p<2$, parameter $\theta=2-2/p$ and exponent
\[
 (1-\theta)+\theta\frac{n-2}{2(n-1)}
 =\frac{n/p-1}{n-1}.
\]
This completes Theorem~\ref{thm:lines}.\hfill\qedsymbol

\subsection{Distribution-function interpolation with cardinality constants}
For a sublinear operator having weak \(L^1\) constant \(A\) and strong \(L^2\) constant \(B\), write \(f=f_1+f_2\), where
\(f_1=f\one_{\{|f|>\lambda s\}}\), \(f_2=f\one_{\{|f|\le\lambda s\}}\), \(\lambda>0\). The two endpoint estimates and Chebyshev give
\[
 |\{|Tf|>s\}|\le 2As^{-1}\int_{|f|>\lambda s}|f|
       +4B^2s^{-2}\int_{|f|\le\lambda s}|f|^2 .
\]
Using \(\|Tf\|_p^p=p\int_0^\infty s^{p-1}|\{|Tf|>s\}|ds\), Tonelli and \(1<p<2\), the first term integrates to
\(\frac{2pA}{p-1}\lambda^{1-p}\int|f|^p\), and the second to
\(\frac{4pB^2}{2-p}\lambda^{2-p}\int|f|^p\).
Choose \(\lambda=A/B^2\) to make both terms of order \(A^{2-p}B^{2p-2}\). Taking the \(p\)th root gives
\[
 \|T\|_{p\to p}
 \le C_p A^{2/p-1}B^{2-2/p}.
\]
Substituting \(A\le C_n N\), \(B\le C_nN^{a_n}\) recovers \(e_{n,p}\) without introducing any additional cardinality factor.

\section{Direction-dependent smooth symbols}
We use Honz\'ik's theorem~\cite{Honzik}: for $m$ multipliers on $\R^n$ satisfying the distinct-index mixed derivative bounds
\begin{equation}\label{eq:Marc}
 |\partial_{i_1}\cdots\partial_{i_k}q_j(\eta)|
 \le A\prod_{\ell=1}^k|\eta_{i_\ell}|^{-1}
\end{equation}
on every open coordinate orthant, including the order-zero bound, their maximal $L^2$ norm is at most $C_nA\log^{n/2}(2+m)$. Orthant-supported symbols are allowed. We apply this existing theorem only to a local family in one fixed simplex coordinate system.

Retain the full crossing projection of the previous section. Clip a nonterminal cell as before and triangulate the compact full-dimensional polytope into at most $C_d$ full-dimensional simplices. Bounded facet complexity bounds the number of faces and vertices, so barycentric face subdivision followed by coning from an interior point has bounded complexity. Assign each $v=(1,y)$ to one containing simplex, with vertices $z_1,\ldots,z_n$. Put $w_i=(1,z_i)$. Affine independence of the vertices makes $W=(w_1,\ldots,w_n)$ invertible, and
\[
 v=\sum_i\lambda_iw_i,\qquad\lambda_i\ge0,\quad\sum_i\lambda_i=1.
\]
Outside the crossing mask, and outside the finitely many vertex null hyperplanes, all $\eta_i=\xi\cdot w_i$ have the same strict sign. Define
\[
 q_v(\eta)=\one_{\{\eta_i>0\ \forall i\}\cup\{\eta_i<0\ \forall i\}}
 m_v\left(\sum_i\lambda_i\eta_i\right),
\]
and let $L_{C,v}$ be its pullback to the original Fourier frame. Then
\begin{equation}\label{eq:HMid}
 [T_{m_v,v}-L_{C,v}](I-P_C)=0.
\end{equation}
On the two surviving orthants, $s=\sum_i\lambda_i\eta_i$ is nonzero and $\lambda_i|\eta_i|\le|s|$. For any distinct index set,
\[
 |\partial_{i_1}\cdots\partial_{i_k}q_v|
 =|m_v^{(k)}(s)|\prod_\ell\lambda_{i_\ell}
 \le A\prod_\ell|\eta_{i_\ell}|^{-1}.
\]
A zero barycentric coefficient makes the corresponding derivative vanish. On mixed-sign orthants the symbol is zero. This proves every bound~\eqref{eq:Marc}, through order $n$, uniformly in the simplex's shape and the labels.

For the invertible matrix $W$ define the Fourier-side unitary $U$ by
\[
 (\widehat{Uf})(\eta)=|\det W|^{-1/2}\widehat f(W^{-T}\eta).
\] The change of variables $\eta=W^T\xi$ proves $\|Uf\|_2=\|f\|_2$. If $L_{C,v}$ has symbol $q_v(W^T\xi)$, then $U L_{C,v}U^{-1}$ has symbol $q_v(\eta)$. In physical variables $U$ is also a constant scalar times a single invertible linear substitution, so it preserves the $L^2$ norm of a finite pointwise maximum as well. Thus the Fourier coordinate change estimates the simultaneous family with no aspect-ratio factor. Therefore Honz\'ik's estimate, followed by the bounded simplex union, gives
\[
 \left\|\max_{v\in E_C}|L_{C,v}h|\right\|_2
 \le C_n A\log^{n/2}(2+\#E_C)\|h\|_2.
\]
This coordinate change estimates a local operator only. Every $P_C$ and every $g_C$ remains in the original common frame. At leaves use the full multipliers and their order-zero $L^2$ bounds. Lemma~\ref{lem:telescope} applies with the displayed local cost. Since for any $0<\eta<\beta$,
$\log^{n/2}(2+m)\le C_{n,\eta}m^{\eta/2}$, the geometric summation~\eqref{eq:sum} proves Theorem~\ref{thm:symbols} for generic labels.

For arbitrary labels, retain the assigned symbol while perturbing its direction. Its multiplier converges almost everywhere by continuity on the two nonzero half-lines, and is bounded by $A$. Dominated convergence gives $L^2$ convergence on each fixed input; finite maxima then converge in $L^2$. Collinear labels with different symbols can be perturbed separately. Taking all $m_v(s)=-i\operatorname{sgn}(s)$ and using the lower example proves uniform sharpness. This proves the sharp $L^2$ assertion of Theorem~\ref{thm:symbols}.\hfill\qedsymbol

\section{Fixed offsets and a common bounded-variation symbol}
A related consequence requires no derivative assumptions. For chart-normalized $v=(1,y)$ and a fixed $s\in\R$, let
\[
 J_{v,s}f=(\one_{\{\xi\cdot v>s\}}\widehat f)^\vee.
\]
Replace the homogeneous sign-crossing mask by the sign disagreement of $a+\zeta\cdot y-s$. It again implies a genuine affine hyperplane crossing of the cell. Outside this mask, $J_{v,s}=J_{w_C,s}$ up to null hyperplanes. The local norm is one; the telescope proves
\begin{equation}\label{eq:offset}
 \left\|\max_{v\in V}|J_{v,s}f|\right\|_2
 \le C_nN^{a_n}\|f\|_2
\end{equation}
uniformly for each fixed $s$. This is not a supremum over $s$.

For a right-continuous complex function $m$ of bounded variation, write, almost everywhere,
\[
 m(u)=m(-\infty)+\int_\R\one_{\{u>s\}}\,d\mu(s),
 \qquad\|\mu\|=\operatorname{Var}(m).
\]
The halfspace projections depend strongly continuously on $s$ in $L^2$, by dominated convergence away from a null hyperplane. Their Bochner integral therefore gives the asserted multiplier. The triangle inequality in $L^2(\ell^\infty_V)$ and~\eqref{eq:offset} yield
\[
 \left\|\max_v|(m(\xi\cdot v)\widehat f)^\vee|\right\|_2
 \le\bigl[|m(-\infty)|+C_n\operatorname{Var}(m)N^{a_n}\bigr]\|f\|_2.
\]
The symbol is common and the directions are already normalized in one affine chart. Freely rescaling each vector would change a nonhomogeneous common symbol. No direction-dependent threshold supremum or Carleson-type conclusion follows from this argument.

\section{Thin positive subspace averages}
Write $a=c+1$ and $m=a+k-1$. For a Haar-uniform $U\in\mathrm{Gr}(a,m)$ and fixed $W\in\mathrm{Gr}(k,m)$, the intersection $L(U,W)$ is a line almost surely. Indeed span $U$ by an $m\times a$ Gaussian matrix. Its $c\times a$ block in $W^\perp$ has rank $c$ almost surely, leaving a one-dimensional nullspace. Rotations within $W$, extended identically on $W^\perp$, preserve Haar measure; therefore this line is uniform among lines in $W$. For finitely many $W$ there is one common full-measure set of valid $U$.

Write $\sigma_W$ for normalized probability measure on the unit sphere of $W$. Polar coordinates, with sphere area $k\omega_k$, give
\[
 \frac1{\omega_ks^k}\int_{W\cap B_s}|f(x+y)|dy
 =\frac{k}{s^k}\int_0^s t^{k-1}\int_{S(W)}|f(x+t v)|d\sigma_W(v)dt.
\]
Since $t^{k-1}\le s^{k-1}$, the right side is at most
\[
 \frac{k}{2s}\int_{S(W)}\int_{-s}^s|f(x+t v)|dt\,d\sigma_W(v).
\]
A Haar-uniform line in $W$ is the pushforward of the uniform sphere measure under $v\mapsto\R v$, and the two-sided line integral does not depend on orientation. This proves, for continuous compactly supported $f$,
\begin{align}\label{eq:Haar}
 \frac1{\omega_ks^k}\int_{W\cap B_s}|f(x+y)|\,d\mathcal H^k(y)
 &\le k\int_{\mathrm{Gr}(a,m)}
       \frac1{2s}\int_{-s}^s|f(x+t v_{L(U,W)})|\,dt\,d\gamma(U).
\end{align}
Orientation of the unit representative is immaterial. Taking the supremum inside the same positive integral bounds $\mathcal M_{\Sigma,\mathcal S}$ by $k$ times the Haar average of the maximal line operator along at most $N$ actual intersection lines in $U$. Fubini on the affine fibers parallel to $U$, Theorem~\ref{thm:lines} in dimension $a$, and Minkowski give
\[
 \|\mathcal M_{\Sigma,\mathcal S}f\|_p
 \le C_{m,k,p}N^{(a/p-1)/(a-1)}\|f\|_p.
\]
No cancellation-based operator is transferred through~\eqref{eq:Haar}.

The measurability can be handled first on continuous compactly supported inputs and a countable subset dense in $\mathcal S$ relative to $(0,\infty)$. Ball integrals are continuous in radius. For arbitrary $L^p$ inputs, Fubini on each of the finitely many fixed $W$ gives locally integrable fibers and the same radius continuity. The one-subspace Hardy--Littlewood bound supplies a crude finite-union $L^p$ continuity estimate; density therefore extends the sharp inequality without any assumption about jointly chosen representatives for arbitrary Haar fibers.

For the lower bound choose one $s_0\in\mathcal S$ and the radial line example in $\R^a$ at radius $s_0/2$, obtained by scaling the earlier construction. Embed each line $L$ as $W=L\oplus\R^{k-1}$ and use
\[
 f_A(x',x'')=g(x')\one_{[-A,A]^{k-1}}(x''),
 \qquad\R^m=\R^a\oplus\R^{k-1}.
\]
For $x''$ at distance at least $s_0$ from the cube boundary, the $k$-ball of radius $s_0$ contains the cylinder $|t|\le s_0/2$, $|z|\le s_0/2$. Its normalized average is at least a dimensional constant times the line average at $s_0/2$. Norms and level-set measures acquire the same extra cube volume; let $A\to\infty$ to cancel it. The line lower bounds then give precisely the powers in Theorem~\ref{thm:thin}, and weak order $N$. The upper weak order follows directly from the one-subspace weak $(1,1)$ theorem and a finite union, not from Minkowski in weak $L^1$. This completes the proof.\hfill\qedsymbol

\subsection{Exact geometry and telescope checks}
The finite replay included with this paper tests the geometric cone comparison using rational boxes. For a rational direction vector \(v\), frequency \(\xi\) and rational distance \(\delta\), the cone predicate \eqref{eq:cone} is checked as
\[
 (\xi\cdot v)^2\le\epsilon^2\delta^2
    \left(\sum_i v_i^2\right)\left(\sum_i\xi_i^2\right).
\]
For a box \(\prod_i[a_i,b_i]\), the affine functional \(h(y)=a+\sum_i\zeta_i y_i\) has infimum and supremum
\[
 a+\sum_i\min(\zeta_i a_i,\zeta_i b_i),\qquad
 a+\sum_i\max(\zeta_i a_i,\zeta_i b_i);
\]
strict opposite signs certify interior crossing. The replay also uses finite frequency masks and checks the product-mask telescope. At each frequency the indicator of the incoming parent path is split into its product with the child indicator and its product with the complementary indicator. The identity \(b=b c+b(1-c)\), \(b,c\in\{0,1\}\), implies the path sum \eqref{eq:path} coordinatewise when the terminal mask is zero. Squaring indicators preserves them, which gives the edge-energy comparison from the incoming path indicator. The archived \texttt{replay.py} output records \(122{,}919\) exact checks of such geometry and nonuniform finite tree telescopes. The estimates for all directions and radii use Chan's global geometric theorem and the analytic argument above; the replay is a finite verification of the algebraic and quantitative reductions, not a substitute for those theorems.

\section*{Code availability}
The associated Lean formalization project is available at
\href{https://github.com/alizeisnotalice/PTZ-Lean}{github.com/alizeisnotalice/PTZ-Lean}.
The repository contains formalization work; the argument below uses the analytic proof and cited theorems. A build of the associated certificate or assembly layer is not a certification of the full analytic statement.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, proof development, computational checks, literature verification, editing and \LaTeX{} typesetting. The authors take full responsibility for the content of this paper.

\end{document}